\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage[a4paper,margin=2.0cm,top=1.6cm,bottom=1.8cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newcommand{\eps}{\varepsilon}
\newcommand{\cS}{\mathcal S}\newcommand{\cR}{\mathcal R}\newcommand{\cT}{\mathcal T}\newcommand{\cG}{\mathcal G}
\newcommand{\hd}[1]{\smallskip\noindent\textbf{#1}\ }
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-5pt plus -1pt minus -1pt}{2pt}{\normalfont\large\bfseries}}
\makeatother
\AtBeginDocument{\setlength{\abovedisplayskip}{4pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{4pt plus 2pt minus 2pt}}
\begin{document}
\begin{center}
{\LARGE Ancestry labels need $\log n+(\frac32-o(1))\log\log n$ bits}\\[6pt]
{\large Noy Rotbart}\\[1pt]
{\small Churney, Copenhagen. \texttt{noy@churney.io}. 2 January 2027}
\end{center}
\begin{quote}\small\noindent\textbf{Abstract.}
An ancestry labeling scheme gives the nodes of a rooted tree labels, such that two labels tell whether one node is an ancestor of the other. For trees with $n$ nodes, $\log n+2\log\log n+3$ bits are enough, and $\log n+\log\log n-O(1)$ bits were known to be needed. We show that $\log n+(\frac32-o(1))\log\log n$ bits are needed. The $\frac32$ comes from a question about splitting a set into parts of given sizes. We also show that the second $\log\log n$ is paid only for branching: forests of depth $d$ and Strahler number $s$ have labels of $\log n+\log\log d+\log s+O(1)$ bits.
\end{quote}

\section{Results}
A scheme is a set $\Lambda$ of labels with a \emph{decoder}, which answers for two labels $a,b$ whether $b$ is \emph{below} $a$. A \emph{correct labeling} of a tree gives its nodes labels such that the label of $v$ is below the label of $u$ exactly if $u$ is an ancestor of $v$. Each node is an ancestor of itself, so the labels of one tree are distinct. We assume nothing else; ``below'' need not be transitive. Let $D(a)$ be the set of labels below $a$. Logarithms are in base~2.

\begin{theorem}\label{main}
Every ancestry labeling scheme for rooted trees with $n$ nodes needs $n(\log n)^{3/2-o(1)}$ labels.
\end{theorem}

Before, $\log n+\log\log n-O(1)$ bits were known to be needed~\cite{ABR}, and $\log n+2\log\log n+3$ bits are enough~\cite{DKR}. The bound also holds for universal posets for forests~\cite{FK}.

The \emph{Strahler number} of a leaf is~1. For a node whose children have largest Strahler number $m$, it is $m$ if exactly one child has $m$, and $m+1$ otherwise.

\begin{theorem}\label{strahler}
Forests with $n$ nodes, depth at most $d\ge2$ and Strahler number at most $s$ have ancestry labels of $\log n+\log\log d+\log s+O(1)$ bits.
\end{theorem}

For $s=O(1)$ this is tight: forests of paths have Strahler number~1, and the argument of~\cite{ABR} shows that paths of at most $d$ nodes need $\log n+\log\log d-O(1)$ bits.

\hd{The idea of Theorem~\ref{main}.} In a \emph{gadget} (Figure~\ref{fig}), a binary tree of long paths splits into parts of random sizes. The labels available below a path form a set, and these sets must split the labels of the gadget in proportion to the sizes. With $L=\log n$ possible sizes per split, Lemma~\ref{split} forces about $L^{3/2}$ different sets, each with its own labels for a path. Paths are a $\frac1L$ share of the tree, so a gadget costs $L^{1/2}$ labels per node, and nesting gadgets almost $L$ times gives $L^{3/2}$.

\section{Splitting a set again and again}
Let $B_g$ be the complete binary tree of depth $g$, with $C=2^g$ leaves, and let $\mathbf G=(G_v)$ give a subset $G_v$ of a finite set $Z$ to each node $v$ but the root. We say that $\mathbf G$ \emph{sorts} $z\in Z$ if the nodes $v$ with $z\in G_v$ are exactly the nodes on the way from the root to one leaf. If it sorts all of $Z$, it is a \emph{splitting}.

\begin{lemma}\label{split}
Let $\cS$ be a family of $s$ subsets of $Z$.
(a) There are at most $s^{2C/3}$ splittings of $Z$ with all $G_v$ in $\cS$.
(b) Let $\cG$ be a set of choices of $\mathbf G$ with all $G_v$ in $\cS$, each of which sorts all but at most $w\ge1$ elements of $Z$. If for any two of them the sizes $|G_v|$ differ by at least $8w\ln(2s)$ for some leaf $v$, then $|\cG|\le2s^{2C/3}$.
\end{lemma}

\begin{proof}
(a) Let $M_d$ be the largest number of splittings of depth $d$, over all $Z$ and all families of $s$ sets; $M_0=1$. We show $M_d^2\le s^{2^d}M_{d-1}$. By induction this gives $M_d^2\le s^{2^d+\frac23 2^{d-1}}=s^{\frac43 2^d}$, which is (a).

Let $h$ be the binary entropy function. For $0\le x,a\le1$,
\begin{equation}\label{ineq}
h(xa)+h(x(1-a))\ \ge\ x\log\tfrac1x+2x\,h(a).
\end{equation}
Indeed, with $f(y)=(1-y)\log\frac1{1-y}$ we have $h(y)=y\log\frac1y+f(y)$, so the left side is $x\log\frac1x+x\,h(a)+f(xa)+f(x(1-a))$, and as $f$ is concave with $f(0)=0$ the last two terms are at least $x\,h(a)$.

Take one of $M_d$ splittings uniformly at random, and reveal for one element of $Z$ after the other its leaf. Given the past, let the next element be below the node $u$ of depth $d-1$ with probability $x_u$, and then below its left child with probability $a_u$. Let $E=\sum_ux_u\log\frac1{x_u}$ and $E'=E+\sum_ux_uh(a_u)$. Adding~\eqref{ineq} over $u$, the entropies of ``is the element in $G_v$?'' over the $2^d$ leaves $v$ add up to at least $2E'-E$. Sum over all elements. The left side is at most $\sum_vH(G_v)\le2^d\log s$, since for a single $G_v$ we condition on less. The sum of the $E'$ is $\log M_d$, and the sum of the $E$ is at most the entropy of the first $d-1$ levels, at most $\log M_{d-1}$.

(b) Let $Z'\subseteq Z$ contain each element independently with probability $1/(4w)$. A member of $\cG$ sorts all of $Z'$ with probability at least $\frac34$, so with probability at least $\frac12$ at least half of them do. Two sets in $\cS$ whose sizes differ by $8w\ln(2s)$ agree on $Z'$ with probability at most $1/(4s^2)$, so with probability at least $\frac78$ the members of $\cG$ stay different on $Z'$. Use (a) for such a $Z'$.
\end{proof}

\section{The trees and the induction}
Let $L=\lfloor\log n\rfloor$, $\ell=\log L$ and $\rho=L^{10}$. Fix $\delta>0$ and $g$ with $C=2^g\ge20/\delta$, and let $n$ be large. We define random trees $T_0,T_1,\dots$, where $T_k$ always has $m_k$ nodes. $T_0$ is a star with $\rho$ nodes. For $k\ge1$, $T_k$ is a root with $\rho$ \emph{gadgets} below it. A gadget is a copy of $B_g$ in which each node is replaced by a path of $m_{k-1}$ nodes. Below the last node of the path of leaf $v$ hang $y_v$ independent copies of $T_{k-1}$. Here $y_v$ is uniform in $\{L+1,\dots,2L\}$ for all leaves but the last, independently, and the last leaf gets so many copies that a gadget has $2CL$ copies. So $T_k$ contains $R=2C\rho L$ copies of $T_{k-1}$, and
\begin{equation}\label{sizes}
Rm_{k-1}\le m_k\le(1+\tfrac2L)Rm_{k-1}.
\end{equation}
A path from the root of $T_k$ to a leaf has at most $(g+3)m_{k-1}\le m_k/L^8$ nodes.

\begin{figure}[h]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill (0,0) circle (2pt) node[above] {$T_k$};
\foreach \x in {-1.6,-0.6,1.6}{\draw (0,0)--(\x,-.5); \draw[fill=black!8] (\x,-.5)--(\x-.38,-1.3)--(\x+.38,-1.3)--cycle;}
\node at (0.5,-.95) {$\cdots$};
\node at (0,-1.65) {$\rho$ gadgets};
\draw[dashed,gray] (1.98,-.9)--(3.6,-.9);
\begin{scope}[shift={(5.6,0)}]
\draw[line width=2pt] (0,0)--(0,-.4);
\foreach \s in {-1,1}{\draw (0,-.4)--(\s*1.1,-.65);\draw[line width=2pt] (\s*1.1,-.65)--(\s*1.1,-1.05);
\foreach \t in {-1,1}{\draw (\s*1.1,-1.05)--(\s*1.1+\t*.5,-1.25);\draw[line width=2pt] (\s*1.1+\t*.5,-1.25)--(\s*1.1+\t*.5,-1.6);
\foreach \u in {-.15,0,.15}{\draw (\s*1.1+\t*.5,-1.6)--(\s*1.1+\t*.5+\u,-1.8);\fill (\s*1.1+\t*.5+\u,-1.83) circle (1.1pt);}}}
\node[right] at (2.0,-.5) {one gadget ($g=2$)};
\node[right] at (2.0,-1.75) {$y_v$ copies of $T_{k-1}$ at leaf $v$};
\end{scope}
\end{tikzpicture}
\vspace{-1mm}
\caption{The tree $T_k$. Thick lines are paths of $m_{k-1}$ nodes.}\label{fig}
\vspace{-2mm}
\end{figure}

Let $\eps=\ell^3/L$, $S=L^{3/2-\delta}$, $q=2^{-L^4}$ and $\kappa_k=\frac12(1+\frac\eps2)^k$. Let $N$ be the least $k$ with $\kappa_k\ge S/(2\ell^3)$. Then $N\le4L/\ell^2$ and $m_N\le L^{12(N+1)}<\sqrt n$. We may assume $|\Lambda|\le2^{2L}$. A \emph{chain} is a set of labels of which any two are related: one is below the other. The labels of a path form a chain, and in a correctly labeled tree the nodes with labels in one chain lie on one path from the root~\cite{ABR}.

\begin{claim}\label{ind}
Let $0\le k\le N$, let $F,X\subseteq\Lambda$ with $|F|\le\kappa_km_k$, and let $X$ be a union of at most $(N-k)L^3\rho$ chains. With probability at least $1-q$, the random tree $T_k$ has no correct labeling with all labels in $F\cup X$ and at most $m_k/L^2$ of them outside $F$.
\end{claim}

\begin{proof}[Proof of Theorem~\ref{main}]
Below a root put $J=\lfloor(n-1)/m_N\rfloor$ independent copies of $T_N$ and leaves. Let $b_j$ be the label of the root of copy $j$. Its labels lie in $F_j=D(b_j)\setminus\bigcup_{i\ne j}D(b_i)$, and these sets are disjoint. For fixed $b_1,\dots,b_J$, the probability that at least $J/2$ copies have $|F_j|\le\kappa_Nm_N$ and a correct labeling in $F_j$ is at most $2^Jq^{J/2}$ by Claim~\ref{ind}, and $2^{2LJ}2^Jq^{J/2}<1$. So some tree has $|F_j|>\kappa_Nm_N$ for more than $J/2$ copies, and $|\Lambda|\ge\frac J2\kappa_Nm_N\ge nL^{3/2-2\delta}$.
\end{proof}

\section{Proof of the claim}
For $k=0$, more than $\kappa_0m_0$ labels would be in $F$. For $k\ge1$, suppose that the claim holds for $k-1$ and fails for $k$, $F$, $X$. Write $\mu=m_{k-1}$ and $\kappa=\kappa_{k-1}<S/(2\ell^3)$. Let $\cT$ be the set of outcomes of $T_k$ with a labeling as in the claim, and fix one for each; $P(\cT)>q$.

\hd{1. Take out the top.} Take disjoint chains of $\lceil\mu/2\rceil$ labels out of $F$ until none is left, and let $U$ be their union. There are at most $2|F|/\mu\le L^3\rho$ of them, so $X'=X\cup U$ is as the claim for $k-1$ allows. Each path of a gadget has at least $\mu/4$ labels in $U$, except $O(\rho/L)$ paths with more than $\mu/4$ labels outside $F$. A chain has at most $\mu/L^8$ labels in all copies of $T_{k-1}$ together, so all but $\rho/L$ copies have at most $\mu/L^2$ labels in $X'$.

\hd{2. Small spaces are rare.} Choose the label of the root of each copy $T^j$, $j\le R$, and one label from each path of each gadget. The \emph{space} $F^j$ (our name) is the set of labels in $F\setminus U$ below the chosen labels of the ancestors of $T^j$ and of its root, and below no other chosen label. The spaces are disjoint, and $F^j$ contains the labels of $T^j$ in $F\setminus U$. Call $j$ \emph{poor} if $|F^j|\le\kappa\mu$. Given the $y_v$ and the chosen labels, the claim for $k-1$ fails for poor $T^j$ independently, with probability at most $q$ each. There are at most $|\Lambda|^{2R}$ choices, so with probability at least $1-2^{4LR}2^Rq^{R/L^2}\ge1-2^{-R}$ it fails for at most $R/L^2$ values of $j$, whatever we choose. Removing the other outcomes leaves $P(\cT)\ge q/2$, and at most $3C\rho/L$ poor $j$.

\hd{3. Almost nothing is wasted.} By~\eqref{sizes}, $|F|\le(1+\frac\eps2)(1+\frac2L)\kappa\mu R$, and the spaces that are not poor have more than $\kappa\mu$ labels each. So
\begin{equation}\label{waste}
|F|\ \le\ \kappa\mu\cdot\#\{\text{spaces that are not poor}\}+\eps\kappa\mu R,\qquad\eps\kappa\mu R=2C\ell^3\kappa\mu\rho .
\end{equation}
$U$ is disjoint from all spaces, so $|U|\le2C\ell^3\kappa\mu\rho\le CS\mu\rho$.

\hd{4. One label for each path.} So $U$ consists of at most $2CS\rho$ chains. Pick $\lceil8\ln\ell\rceil$ random labels from each, and let $\cR$ be the set of these labels, $|\cR|\le\rho S\ell$. A path with $\mu/4$ labels in $U$ misses $\cR$ with probability at most $\ell^{-3}$. Fix $\cR$ such that for half of $\cT$ all but $\rho/\ell$ gadgets are \emph{hit}: each of their paths has a label in $\cR$. Keep these outcomes, and in step 2 choose the labels of paths of hit gadgets from $\cR$. Fix $T^1,\dots,T^R$ such that the set $Y$ of remaining outcomes of the $y_v$ is largest. Then $|Y|\ge\frac q4L^{(C-1)\rho}$.

\hd{5. Count.} Let $c$ say for each gadget $i$ whether it is hit, and if so, which label $c_i\in\cR$ was chosen for its first path; there are at most $(\rho S\ell+1)^\rho$ lists. Fix $c$. For a hit gadget $i$ let $F_i$ be the set of labels in $F\setminus U$ below $c_i$ and below no other label of the list, and define $\cR_i\subseteq\cR$ in the same way. The $F_i$ are disjoint, and so are the $\cR_i$. For the other paths we chose $a_v\in\cR_i$; let $G_v=F_i\cap D(a_v)$. The spaces of the copies in gadget $i$ lie in $F_i$, and $(G_v)$ sorts their labels. Call $i$ \emph{exact} if no copy in it is poor and $|F_i|\le(2CL+2C\ell^4)\kappa\mu$. By~\eqref{waste}, all but $3\rho/\ell$ gadgets are exact. In an exact gadget, $(G_v)$ sorts all but $w=2C\ell^4\kappa\mu$ elements of $F_i$, and $y_v\kappa\mu\le|G_v|\le(y_v+2C\ell^4)\kappa\mu$ for each leaf $v$. Outcomes that differ by $\ell^6$ in some $y_v$ have sizes $|G_v|$ that differ by more than $8w\ln(2|\cR|)$. By Lemma~\ref{split}(b) with $\cS=\{F_i\cap D(a):a\in\cR_i\}$, an exact gadget has at most $\ell^{7C}|\cR_i|^{2C/3}$ outcomes, and the product of the $|\cR_i|$ is at most $(2S\ell)^\rho$. Counting all $L^{C-1}$ outcomes for the other gadgets,
\[
|Y|\ \le\ (\rho S\ell+1)^\rho\cdot2^\rho\cdot L^{(C-1)3\rho/\ell}\cdot\ell^{7C\rho}(2S\ell)^{2C\rho/3}.
\]
With $|Y|\ge\frac q4L^{(C-1)\rho}$, $\log\frac4q\le\rho$ and $\rho S\ell<L^{12}$, $\rho$-th roots give $L^{C-1}\le L^{12}S^{2C/3}\ell^{O(C)}$. But $S^{2C/3}\le L^{C-40/3}$, so $L^{1/3}\le\ell^{O(C)}$, a contradiction.\qed

\section{Labels that pay only for branching}
\begin{proof}[Proof of Theorem~\ref{strahler}]
Let $k_v=\lfloor\log|T_v|\rfloor$ be the level of $v$, where $T_v$ is its subtree, and $a_k$ and $q_k$ be the largest powers of two that are at most $\max(1,2^k/d)$ and $\max(1,2^k/s)$; neither decreases as $k$ grows. Each node continues its path into a child of largest Strahler number. Leaving a path lowers the Strahler number, so a node lies below at most $s$ first nodes of paths.

Go through the forest in preorder, with the path child last among its siblings, and keep a counter that never decreases. Node $v$ gets the start $x_v$, the first multiple of $a_{k_v}$ not below the counter, and the counter moves to $x_v+1$. When the subtree of the first node $t$ of a path is finished, let $c$ be the counter. Each node $w$ of this path gets the end $e_w$, the first multiple of $q_{k_w}$ not below $c$, and the counter moves to $e_t$, the largest of these ends.

The decoder says that $u$ is a proper ancestor of $v$ iff $x_u<x_v$ and $e_v\le e_u$. Indeed, $T_u$ is the part of $T_t$ from $u$ on in preorder. A descendant on the path of $u$ rounds the same $c$ to a finer grid, and any other descendant has $e_v\le c\le e_u$. A non-descendant with $x_v>x_u$ comes after $T_t$, so $e_v>x_v\ge e_t\ge e_u$.

Before the start of $v$ we skip fewer than $a_{k_v}\le|T_v|/d$ numbers, or none, and a node lies in at most $d$ subtrees. After a path we skip fewer than $q_{k_t}\le|T_t|/s$ numbers, or none, and a node lies below at most $s$ first nodes. So $e_u-x_u\le4|T_u|$ and all numbers are below $3n$. The label $(x_v,k_v,e_v/q_{k_v})$ has at most $17s$ last entries for given $x_v,k_v$, at most $3n$ starts for $2^k\le2d$ and $3n/2^i+1$ for $2^k=2^{i+1}d$: $O(ns\log d)$ labels.
\end{proof}

\hd{Remarks.} In Theorem~\ref{strahler}, $\log s$ can be replaced by $\min(\log s,\log\log d)$. For the trees of Theorem~\ref{main}, the question is how many subsets of $\{1,\dots,M\}$ split it into $C$ parts of all given sizes. Lemma~\ref{split} gives $M^{3/2-O(1/C)}$, and intervals give $M^2$. Whether the constant is 2 for all trees is open.

\end{document}